\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={The sharp sorting time of the partially restricted monotone stack},
pdfauthor={Daniel Cahill}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\id}{\operatorname{id}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\asc}{\mathord{\uparrow}}
\newcommand{\desc}{\mathord{\downarrow}}
\title{\color{ink}\bfseries The sharp sorting time of the\\partially restricted monotone stack}
\author{Daniel Cahill\\Independent researcher, Ireland}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Mi, Xu and Yang conjectured that the largest number of iterations of
their monotone-stack map needed to reach the identity on permutations
of length $n\geq3$ is $2n-3$ for odd $n$ and $2n-4$ for even $n$.
Their paper establishes the corresponding lower bounds. We prove
the missing upper bounds using permanence of right-to-left extrema,
growth of consecutive extreme blocks, and an invariant pairing the
extreme pivots in the case where every interior label becomes a
pivot. An explicit uniform orbit gives equality in both parities.
The full original statement, including the legal-stack operation,
least nonnegative hitting time and sharp witness, is formalized in
Lean 4.
\end{abstract}

\section{The map and the conjecture}
Let $S_n$ denote the words containing each of $1,\ldots,n$ exactly
once. Write $\id_n=(1,\ldots,n)$ and $\rev_n=(n,\ldots,1)$.
Mi, Xu and Yang \cite{mi}, Section 4, study
$t=s_{(\{12,21\},1)}$. Read the input from left to right. Push the
next value if the resulting stack avoids at least one of the
patterns $12$ and $21$; otherwise pop the top to the output and
retry. After all input is read, pop the remaining stack to the
output. Since the values are distinct, the admissible stacks are
exactly the strictly increasing or strictly decreasing stacks,
including stacks of length at most one.

They prove eventual sorting (Theorem 4.2) and ask for the exact
maximum of the least nonnegative integer $m_t(\pi)$ such that
$t^{m_t(\pi)}(\pi)=\id_n$ (Conjecture 4.1).
Their Lemmas 4.6 and 4.7 supply lower bounds of the asserted size.
Our result is the full conjecture, with a proof of the upper
bounds and an explicit uniform extremizing word. No assertion
about the distinct composite map in their Section 5 is made.

\begin{theorem}\label{main}
For every $n\geq3$,
\[
\max_{\pi\in S_n} m_t(\pi)=
\begin{cases}
2n-3,& n\text{ odd},\\
2n-4,& n\text{ even}.
\end{cases}
\]
The word $(2,3,\ldots,n-1,1,n)$ attains this maximum for every such $n$.
\end{theorem}

\section{The pivot description}
The first value $a$ of a word is its \emph{pivot}. It stays at the
bottom of the stack until the final drain: as soon as the stack is
reduced to the singleton $a$, any new distinct value can be pushed
(also \cite[Proposition 4.1]{mi}).
Divide the tail into maximal consecutive runs below or above $a$.
At a change of side all entries above the pivot must pop.
Each lower run is processed by the ordinary ascending
stack-sorting map (descending stack from bottom to top, as in
West's map \cite{west}), and each upper run by its descending
counterpart. Their outputs are concatenated, and $a$ is appended.

Here is an equivalent description useful for formal verification.
For distinct tail values $x,z$, let
\[
H_a(x,z)=
\begin{cases}
x<z,&x<a,\\
z<x,&x>a.
\end{cases}
\]
The value $x$ is popped precisely when the first subsequent input
$z$ satisfying $H_a(x,z)$ arrives, or at the final drain if no
such input exists. Indeed, while $x$ is held, any entries above it
are on its side of $a$ and are strictly nearer the admissible
pushing direction. A trigger for $x$ also pops all of those
entries, and a nontrigger cannot pop $x$.

Consequently, for two tail values $x,y$ with $x$ preceding $y$
in the input, $x$ precedes $y$ in the output if and only if there
is a trigger $z$ strictly after $x$ and at or before $y$.
Otherwise $y$ is pushed above $x$ and pops before it. This
criterion is exact even across a change of side. The formal proof
also establishes it from a recursive first-trigger split and
proves that this recursion agrees with the literal greedy
pattern test.

The value complement $\pi_i\mapsto n+1-\pi_i$ exchanges the two
admissible stack orientations and commutes with $t$. In
particular, $t(\id_n)=\rev_n$ and $t(\rev_n)=\id_n$.

Call a word \emph{monotone} if it is either $\id_n$ or $\rev_n$.
Count passes from nonmonotone states until the first monotone
state is reached, writing $c(\pi)$ for this first hitting time.
We will give finite bounds proving that it exists. Since the two
monotone words alternate, the desired $m_t(\pi)$ is either
$c(\pi)$ or $c(\pi)+1$, according to which word is first reached.

\section{Interior pivots are not repeated}
A value is a right-to-left extremum if it is greater than every
later value or smaller than every later value. A last value
satisfies both conditions.

\begin{lemma}\label{rtl}
Every right-to-left extremum remains one under $t$. In
particular, an interior label $a\in\{2,\ldots,n-1\}$ can be a
pivot at most once.
\end{lemma}
\begin{proof}
Suppose $x$ is a right-to-left minimum and $a$ the current
pivot. If $x=a$, it becomes last. If $x<a$, arrival of $x$ pops
all smaller held values; all subsequent inputs are larger than
$x$, and so is the pivot. Thus $x$ remains a right-to-left
minimum. If $a<x$, all inputs after $x$ are on the upper side and
larger than $x$. None can pop $x$; all are output before it, and
any entries remaining beneath it are smaller, as is $a$. Thus
$x$ becomes a right-to-left maximum. Complement proves the
corresponding claim for a right-to-left maximum.

A pivot becomes the last value and hence is right-to-left
extremal from then on. An interior label at the first position
cannot be such an extremum because both $1$ and $n$ follow it.
\end{proof}
Let $I$ be the number of interior pivots in any prefix of
nonmonotone passes. Then $I\leq n-2$. An interior label already
right-to-left extremal in the initial word cannot be a pivot
at all.

We will also use a termination test.

\begin{lemma}\label{allrtl}
If every value of a permutation is a right-to-left extremum,
one application of $t$ gives a monotone word.
\end{lemma}
\begin{proof}
Such a word is obtained by repeatedly choosing the smallest or
largest of the remaining labels. Ordinary descending stack
sorting of a word of this kind gives the decreasing word: if the
first value is largest, it pops at the next smaller input and the
rest sorts independently; if it is smallest, it stays at the
bottom and the rest sorts independently before it drains.
Induction proves the claim, and the ascending version follows by
complement. The first value in our word is a global extreme,
so the pivot description gives the conclusion.
\end{proof}

\section{Charging extreme pivots to blocks}
For a word $\pi$, let $L(\pi)$ be the largest $k$ for which it has
either the contiguous increasing block $(1,\ldots,k)$ anywhere
or the contiguous decreasing block $(k,\ldots,1)$ at its end.
Let $H(\pi)$ be the complementary parameter for the high
labels: $(n,\ldots,n-k+1)$ anywhere, or its increasing reverse
at the end. Each is at least one. The two definitions specify
blocks, not merely subsequences.

\begin{lemma}\label{growth}
Before monotone termination, both block parameters are
nondecreasing under $t$. On a pass with pivot $1$ the low
parameter increases by at least one, and with pivot $n$ the
high parameter increases by at least one.
\end{lemma}
\begin{proof}
The assertions for the low block follow from the stack behavior
in \cite[Lemmas 4.2--4.4]{mi}; we give the details to capture
their simultaneous use as a potential.

If $(1,\ldots,k)$ is a prefix in a nonmonotone word, $k<n$.
The pivot is $1$. These entries stay at the bottom of the
increasing stack. When $k+1$ arrives, it pops all larger entries
held above them; all later inputs are larger than $k+1$.
The final drain therefore ends in $(k+1,k,\ldots,1)$.

If the increasing low block is internal, its pivot must exceed
$k$. At arrival of $1$, any earlier retained values on the lower
side exceed $k$. Each subsequent block input $2,\ldots,k$ pops
its immediate predecessor. The next input, if any, exceeds $k$
and pops $k$ first; otherwise the drain does so. The low block
appears consecutively and in increasing order in the output.

If the low block is the decreasing terminal block, again the
pivot exceeds $k$ unless the whole word was already monotone.
Its consecutive descending entries push in the lower stack and
drain consecutively in increasing order. Complement gives all
high-block assertions.
\end{proof}

Put $S(\pi)=L(\pi)+H(\pi)$. We record two final-stage facts.

\begin{lemma}\label{gap}
If $S(\pi)\geq n$, then $t(\pi)$ is monotone. If
$S(\pi)=n-1$, neither extreme can be the pivot.
\end{lemma}
\begin{proof}
Every label of an increasing low block is a right-to-left
minimum (all smaller labels precede it), and every label of a
decreasing terminal low block is a right-to-left maximum.
The analogous assertion holds for the high block by complement.
If $S\geq n$ their label sets cover all values, so
Lemma~\ref{allrtl} applies.

Now suppose $S=n-1$ and, by complement, that $1$ is the pivot.
The low block is necessarily the increasing prefix
$A=(1,\ldots,L)$. The only value outside the two disjoint
blocks is $x=L+1$. If the high block $B$ is increasing at the
end, the word must be $A\,x\,B$, enlarging the low block.
If $B$ is decreasing, the word is either $A\,x\,B$ or
$A\,B\,x$. In the first case the low block is larger; in the
second case the high block extends through $x$ and is larger.
Both contradict maximality. This covers singleton blocks too.
\end{proof}

Write $E$ for the number of extreme pivots in the prefix of
nonmonotone passes. Suppose $E\geq n-1$. Immediately before
the penultimate extreme pass, there have been at least $n-3$
extreme passes, so Lemma~\ref{growth} gives
$S\geq 2+n-3=n-1$. If equality holds that pass cannot have an
extreme pivot, by Lemma~\ref{gap}. If $S\geq n$, the next state
is already monotone, contradicting the existence of the last
nonmonotone extreme pass. This proves $E\leq n-2$.
For any nonmonotone prefix the total number of passes is
$I+E\leq2n-4$. Consequently $c$ exists for every word and
\begin{equation}\label{generalbound}
c(\pi)\leq2n-4.
\end{equation}

\section{The parity saving}
Only even $n$ needs improvement over \eqref{generalbound}.
We show that whenever the orbit attains the full interior-pivot
count $I=n-2$, its extreme-pivot count $E$ is odd.

If every interior label pivots, neither of the last two initial
values can be interior, because both are right-to-left extrema.
By complement we may assume that these final two values are
$1,n$ in this order.

Consider the following invariant at stages with an even number
of extreme passes already performed: $1$ precedes $n$, and the
subword strictly between them is increasing. It initially holds
with an empty subword. Under an interior pivot $a$, the
increasing subword splits into an increasing group below $a$
followed by an increasing group above $a$. In the lower run
containing $1$, all remaining inputs from $1$ to its end are
increasing. They pop the smaller held values in ascending
order; the final flush is also ascending. Hence the output
from $1$ to the end of that run is increasing. The next run is
on the upper side, and its inputs increase up through $n$.
Thus no entry of that run pops before $n$, and $n$ is its first
output. This proves that the between-extremes invariant is
preserved by an interior pass.

An extreme pivot in such a state can only be $1$. The prefix up
through $n$ is increasing, so $n$ is first to pop and is the next
pivot if termination has not occurred. The output also ends in
$1$. On the following pass at pivot $n$, the tail is processed
by the ascending stack. Its last input is $1$, and the final
drain from $1$ through $n$ is increasing. The invariant is
restored after the pair. Thus extreme passes occur in adjacent
pairs $(1,n)$, except for a possible final unpaired $1$.

After the last interior pivot, all labels are right-to-left
extrema by Lemma~\ref{rtl}. That state is not monotone: its
last entry is the interior pivot. Lemma~\ref{allrtl} gives
monotonicity on the very next pass. The last interior pivot
could not occur between the two members of an extreme pair;
hence there had been an even number of extreme passes, and
exactly one further extreme pass completes the orbit. This is
the desired oddness of $E$.

For even $n$, equality in \eqref{generalbound} would require
both $I=E=n-2$, incompatible with odd $E$. Hence for even $n$,
$c(\pi)\leq2n-5$. Adding at most one pass to reach the identity
gives both asserted upper bounds.

\section{A uniform sharp orbit}
The lower bounds already appear in \cite[Lemmas 4.6--4.7]{mi};
indeed their odd-length family contains our odd witness, and
their even-length discussion gives the word $2314$.
Here is a uniform calculation for the word stated in
Theorem~\ref{main}. For $k\geq1$ and $n-2k\geq1$, let
$\asc[u,v]=(u,u+1,\ldots,v)$ and
$\desc[u,v]=(v,v-1,\ldots,u)$, interpreted as empty if $v<u$.
Concatenation is denoted by juxtaposition. Set
\[
A_k=\asc[k+1,n-k]\,\asc[1,k]\,\asc[n-k+1,n].
\]
If $m=n-2k\geq2$, the following are exact transitions:
\begin{align*}
t(A_k)=B_k={}&
\desc[k+2,n-k]\,\asc[1,k]\,
\desc[n-k+1,n]\,(k+1),\\
t(B_k)=C_k={}&
\asc[1,k]\,\asc[k+2,n-k-1]\,
\desc[n-k+1,n]\,(k+1,n-k),\\
t(C_k)=D_k={}&
\desc[n-k+1,n]\,\desc[k+2,n-k-1]\,
(n-k)\,\desc[1,k+1].
\end{align*}
If $m\geq3$, then $t(D_k)=A_{k+1}$.

For completeness, in $A_k$ the pivot is $k+1$ and the three
runs above, below, above it are increasing. Their respective
outputs are decreasing, increasing and decreasing, proving the
first transition. In $B_k$ the pivot $n-k$ has a lower run
consisting of a descending middle and an increasing low block.
The middle is held beneath the low block, so the low block
emerges in increasing order followed by the middle in
increasing order. The upper high block outputs unchanged,
followed by the lower singleton $k+1$ and the pivot.

In $C_k$ the pivot $1$ holds its low prefix. The increasing
middle pushes, then the descending high block pops from largest
to smallest. The arrival of $k+1$ flushes the remaining middle,
and $n-k$ pushes above $k+1$. The drain gives $n-k$, followed
by $k+1,k,\ldots,1$. This proves the third transition. In
$D_k$ with $m\geq3$, the pivot is $n$; input $n-k$ pops the
descending middle in increasing order while the larger high
entries remain held. The descending low suffix then pushes and
drains in increasing order, followed by the remaining high
entries in increasing order and $n$. This gives $A_{k+1}$.

If $m=1$, the sole middle entry is the pivot in $A_k$ and
\[
t(A_k)=\asc[1,k]\,\desc[k+1,n],
\qquad t^2(A_k)=\rev_n.
\]
If $m=2$, the middle interval in $D_k$ is empty and $D_k=\rev_n$.
All the intermediate $A_k,B_k$ start at interior labels.
Each $C_k$ starts at $1$ but has a descent from a high label to
$k+1$; each $D_k$ for $m\geq3$ starts at $n$ but has an ascent
from its nonempty middle to $n-k$. Thus none is already
monotone, and neither is the displayed intermediate in the
case $m=1$.

Starting from $A_1=(2,3,\ldots,n-1,1,n)$, for $n=2r+1$ there
are $r-1$ full four-pass transitions and two terminal passes,
so the first monotone word is $\rev_n$ at time $4(r-1)+2=2n-4$.
For $n=2r$ there are $r-2$ full transitions and three terminal
passes, giving $\rev_n$ at $4(r-2)+3=2n-5$. These statements
include $n=3$ and $n=4$. One more pass reaches $\id_n$.
This proves sharpness and completes Theorem~\ref{main}.

\section{Formal verification and reproduction}
The accompanying Lean 4 project uses natural-number lists
whose membership and lack of duplicates are proved equivalent
to permutation of the literal list $(1,\ldots,n)$. Its
\texttt{sourcePop} checks the two pairwise monotonicity
predicates and recursively pops on failure, and
\texttt{sourceExecute} runs this source algorithm.
\texttt{sourceT} is proved equal to the exact recursive
first-trigger model for every duplicate-free input.

The block predicates in the verification express the same
contiguous blocks by all relevant pair orders: increasing
internally with every outside label entirely before or after,
or decreasing internally with every outside label before.
All growth, covering and one-gap deductions are proved using
these predicates on actual permutations. The parity invariant,
finite pivot counts, symbolic witness transitions and first-hit
induction are proved without finite enumeration assumptions.
The least nonnegative source-iteration time is defined as
\texttt{mt}, and the final theorem
\texttt{Mi.mt\_maximum} asserts an \texttt{IsGreatest} of its
range over precisely the original permutation type.
The independent import \texttt{MiAudit.exact\_original} expands
both universal upper and sharp existential statements, and
\texttt{MiAudit.exact\_witness} verifies the literal word in the
theorem. The audit also proves the separately stated odd and
even greatest-value results.

The included replay script pins Lean 4.19.0 \cite{lean},
Mathlib v4.19.0 \cite{mathlib}, and all eight transitive
dependencies. It rebuilds all project modules from source in a
fresh directory at trust level zero and imports the independent
audit. Only the standard axiom dependencies
\texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound} are present. The complete sources,
dependency manifest, replay log and SHA-256 manifest accompany
this manuscript. No numerical experiment is used as a proof.

\paragraph{AI-use disclosure.}
The author directed the research. AI tools contributed to
the mathematical proof, the Lean formalization and the
manuscript. The complete arguments and reproducible kernel
verification are supplied to allow independent scrutiny.

\end{document}